\documentclass[11pt, a4paper]{article}
\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\definecolor{LinkBlue}{RGB}{25,55,105}
\usepackage[colorlinks=true,linkcolor=LinkBlue,citecolor=LinkBlue,urlcolor=LinkBlue]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks[2]

\title{On the Generalized Yang Periodicity Conjecture:\\A Simplified Proof for Entire Functions}
\author{Skander Jeddi}
\date{December 25, 2026}

\hypersetup{pdftitle={On the Generalized Yang Periodicity Conjecture: A Simplified Proof for Entire Functions},pdfauthor={Skander Jeddi}}
\begin{document}

\maketitle

\begin{abstract}
Let $f$ be transcendental entire, $n\ge1$, $k\ge2$ and $T\ne0$. If $f^n f^{(k)}$ is $T$-periodic, then $f(z+qT)=f(z)$ for some positive integer $q$, without growth or multiplicity assumptions. We prove this uniformly using an orbit determinant and differential-algebraic exclusion of deficient jet ranks over the periodic field $K$ and over $K(z)$. A regular pole divisor and a finite truncated valuation ring yield rational primitive identities. Twisted residues reduce the intermediate ranks to an odd-order first-integral boundary, closed by the same arguments after changing the base field.
\end{abstract}

\section{Introduction and architecture}\label{sec:intro}

A conjecture of C.~C.~Yang asks whether periodicity of $f f^{(k)}$ forces a transcendental entire function $f$ to be periodic, and more generally whether periodicity of $f^n f^{(k)}$ ($n\ge 1, k\ge 1$) forces periodicity of $f$; see Liu and Korhonen~\cite{LK2020} and Liu, Korhonen and Liu~\cite{LKL2022} for background and partial results under finite-order, hyper-order, or zero-multiplicity restrictions, and~\cite{YZYL2026,ZYYL2026} for specialized second-order and non-entire meromorphic variants.

\begin{theorem}[Unrestricted generalized entire-function Yang periodicity]\label{thm:main}
Let $f\colon\mathbb{C}\to\mathbb{C}$ be a transcendental entire function, let $n\ge 1$ and $k\ge 2$ be integers, and let $T\in\mathbb{C}\setminus\{0\}$. If
\[
  P(z) := f(z)^n f^{(k)}(z)
\]
satisfies $P(z+T)=P(z)$ for all $z\in\mathbb{C}$, then there exists an integer $q\ge 1$ such that
\[
  f(z+qT) = f(z) \qquad \text{for all } z\in\mathbb{C}.
\]
\end{theorem}

\begin{remark}[Boundary conditions and the first-order case $k=1$]\label{rem:boundaries}
(i) \emph{Transcendence is sharp:} any nonconstant polynomial $f$ of degree $1\le\deg f < k$ satisfies $f^n f^{(k)}\equiv 0$ ($T$-periodic for every $T\ne 0$) while having no nonzero period.

(ii) \emph{Multiple periods are sharp:} $f(z)=e^{\alpha z}g(z)$ with $g$ $T$-periodic and $e^{(n+1)\alpha T}=1$ preserves $f^n f^{(k)}$ under $z\mapsto z+T$ while requiring period $(n+1)T$ when $e^{\alpha T}$ is a primitive $(n+1)$-st root of unity.

(iii) \emph{First-order case $k=1$, $n\ge 1$:} Theorem~\ref{thm:main} also holds at $k=1$~\cite{LKL2022}. Indeed, $g:=f^{n+1}$ is transcendental entire and $(g'/(n+1))(z+T)=(g'/(n+1))(z)$ integrates to $g(z+T)=g(z)+C$ ($C\in\mathbb{C}$). If $C=0$, $(f(z+T)/f(z))^{n+1}=1$ gives $f(z+(n+1)T)=f(z)$. If $C\ne 0$, then for five distinct nonzero integers $j_1,\dots,j_5$, every root of $g(z)=-j_s C$ has multiplicity at least $n+1\ge 2$, whence $\overline{N}(r, 1/(g+j_s C))\le \frac{1}{2}T(r,g)+O(1)$, contradicting Nevanlinna's Second Main Theorem $3 T(r,g)\le \sum_{s=1}^5 \overline{N}(r,1/(g+j_s C)) + S(r,g) \le \frac{5}{2}T(r,g) + S(r,g)$~\cite{Hayman}.
\end{remark}

\paragraph{Proof strategy.} Let $K$ be the field of $T$-periodic meromorphic functions and $E=K(f,\ldots,f^{(k-1)})$. If no positive multiple of $T$ is a period of $f$, then $r=\operatorname{trdeg}_K E\ge1$. We exclude full rank with the determinant (Section~\ref{sec:fullrank}) and deficient ranks over $K$ or $K(z)$ (Sections~\ref{sec:rankone}--\ref{sec:intermediate}).

\section{Differential field reduction and normalized-jet proximity}\label{sec:analytic}

Let $\mathcal{M}=\mathcal{M}(\mathbb{C})$ be the field of meromorphic functions on $\mathbb{C}$ with derivation $\partial=d/dz$ ($\ker\partial=\mathbb{C}$). For $T\in\mathbb{C}\setminus\{0\}$, $(\sigma g)(z)=g(z+T)$ is a differential automorphism of $(\mathcal{M},\partial)$ whose fixed field $K := \mathcal{M}^\sigma$ has $\operatorname{char} K = 0$ and $\ker(\partial|_K)=\mathbb{C}$.

\begin{lemma}[No primitive of $1$ over $K$]\label{lem:no-primitive}
No algebraic differential field extension $(L,\delta)$ of $(K,\partial)$ contains an element $\alpha\in L$ with $\delta\alpha = 1$.
\end{lemma}

\begin{proof}
If $a\in K$ satisfied $a'=1$, then $a(z)=z+c$ ($c\in\mathbb{C}$), contradicting $a(z+T)=a(z)$ for $T\ne 0$. In general, let $Q(X)=X^d+\sum_{j=0}^{d-1} c_j X^j\in K[X]$ ($d\ge 1$) be the monic minimal polynomial of $\alpha$ over $K$. Differentiating $Q(\alpha)=0$ with $\delta\alpha=1$ gives $(Q^\partial + Q')(\alpha)=0$, where $Q^\partial(X)=\sum_{j=0}^{d-1} c_j' X^j$. Since $\deg(Q^\partial + Q')\le d-1 < \deg Q$, $Q^\partial + Q' = 0$ in $K[X]$; its $X^{d-1}$-coefficient gives $(-c_{d-1}/d)' = 1$ in $K$, contradiction.
\end{proof}

Throughout the remainder of this section, let $f\colon\mathbb{C}\to\mathbb{C}$ be transcendental entire, $n,k\ge 1$ integers, and $T\in\mathbb{C}\setminus\{0\}$ such that $P := f^n f^{(k)}$ satisfies $\sigma P = P$. Note that $f^{(j)}\not\equiv 0$ for all $j\ge 0$, so $P\in K^\times$ is nonzero entire. Every translate $u_i := \sigma^i f$ ($i\in\mathbb{Z}$) satisfies $u_i^n u_i^{(k)} = P$. Set $m := k-1$, $x_i := f^{(i)}\in\mathcal{M}$ ($0\le i\le m$), and
\[
  E := K(x_0,\dots,x_m)\subset\mathcal{M}, \qquad r := \operatorname{trdeg}_K E \in \{0,1,\dots,k\}.
\]
The derivation $D := \partial|_E$ preserves $E$ via $D x_i = x_{i+1}$ ($0\le i < m$) and $D x_m = P/x_0^n$.

\begin{lemma}[Finite translation-orbit rigidity and power separation]\label{lem:orbit}
Assume $f(z+qT)\not\equiv f(z)$ for every integer $q\ge 1$. Then:
\begin{enumerate}
  \item $x_0 = f$ is transcendental over $K$ (in particular $1\le r\le k$);
  \item for every integer $p\ge 1$ and all distinct $i,j\in\mathbb{Z}$, we have $u_i^p \not\equiv u_j^p$ (in particular $u_i^{n+1}\not\equiv u_j^{n+1}$).
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $f$ satisfied a nonzero $Q(X)\in K[X]$, every translate $u_i$ ($i\ge 0$) would be a root of $Q$ in $\mathcal{M}$, forcing $u_i = u_j$ for some $0\le i < j$ and period $(j-i)T$, contradiction.

(2) If $u_i^p = u_j^p$ with $i < j$, then $(u_j/u_i)^p = 1$ in $\mathcal{M}$, so $u_j/u_i = \zeta\in\mathbb{C}$ with $\zeta^p = 1$. Iterating $\sigma^{j-i}$ $p$ times yields $\sigma^{p(j-i)} f = \zeta^p f = f$, contradiction.
\end{proof}

For any entire solution $u$ of $u^n u^{(k)}=P\not\equiv0$, all $u^{(j)}$ for $0\le j\le k$ are nonzero functions. For $0\le j\le k$, define $h_j(u) := u^{(j)}/u \in \mathcal{M}^\times$ ($h_0(u)=1$) and $s(u) := h_k(u) = P/u^{n+1}$ when $u^n u^{(k)}=P$. Using standard Nevanlinna functions~\cite{Hayman,Laine}, write $\overline{N}(r,1/P)$ for the reduced zero-counting function of $P$, and set $W_B(r) := \log\max(1,B(r)) + \log r + 1$ ($r\ge 1$).

\begin{proposition}[Normalized-jet proximity]\label{prop:proximity}
Let $u_1,\dots,u_M$ ($M\ge 2$) be entire solutions of $u_i^n u_i^{(k)} = P\not\equiv 0$ with $u_i^{n+1}\not\equiv u_\ell^{n+1}$ for $i\ne\ell$. There exist constants $C > 0$, $R_0\ge 1$, and a measurable set $\mathcal{E}\subset[1,\infty)$ of finite linear measure such that for all $1\le i\le M$, $0\le j\le k$, and $r\ge R_0$ outside $\mathcal{E}$,
\[
  m\bigl(r, h_j(u_i)\bigr) \le C\, W_{\overline{N}(\cdot, 1/P)}(r).
\]
\end{proposition}

\begin{proof}
Set $B(r) := \sum_{i=1}^M \sum_{j=0}^k T(r, h_j(u_i))$ ($r\ge 1$). Fix $u = u_i$, pick $v = u_\ell$ ($\ell\ne i$), and put $q := v/u$. Then $q^{n+1} = h_k(u)/h_k(v) \not\equiv 1$ and $q'\not\equiv 0$ (a constant $q=v/u$ would satisfy $q^{n+1}=1$). Basic characteristic rules give $T(r,q)\le B(r)+O(1)$, $T(r,q^{n+1}-1)\le B(r)+O(1)$, and via $q^{(a+1)} = q h_{a+1}(v) - \sum_{b=0}^a \binom{a+1}{b} q^{(b)} h_{a+1-b}(u)$ by induction, $T(r, q^{(a)}) \le C_a(B(r)+1)$ for $0\le a\le k$.

Put $L_j := h_j(u)'/h_j(u)$ ($0\le j < k$) and $L_q := (q^{n+1}-1)'/(q^{n+1}-1)$. Then $h_j(u) = \prod_{\ell=0}^{j-1}(h_1(u) + L_\ell)$, and expanding $v^n (qu)^{(k)} = u^n u^{(k)}$ divided by $u^{n+1}$ gives $(1 - q^{n+1}) h_k(u) = q^n \sum_{a=0}^{k-1} \binom{k}{a+1} q^{(a+1)} h_{k-a-1}(u)$, i.e.
\begin{equation}\label{eq:monic-prod}
  \prod_{\ell=0}^{k-1}\bigl(h_1(u) + L_\ell\bigr) = \sum_{a=0}^{k-1} A_a \prod_{\ell=0}^{k-a-2}\bigl(h_1(u) + L_\ell\bigr),
  \qquad
  A_a := -\frac{1}{n+1}\binom{k}{a+1} L_q \prod_{\ell=0}^{a-1}\frac{(q^{(\ell+1)})'}{q^{(\ell+1)}},
\end{equation}
setting $A_a := 0$ whenever $q^{(a+1)}\equiv 0$. The Lemma on the Logarithmic Derivative~\cite{Hayman} yields $m(r,L_j), m(r,A_a) \le C_1 W_B(r)$ outside a common finite-measure set $\mathcal{E}$ for $r\ge R_0\ge 1$.

Pointwise, if $|h_1(u)| > 2\bigl(1 + \sum_j |L_j| + \sum_a |A_a|\bigr)$, then $|h_1(u)+L_\ell|\in [|h_1(u)|/2, 2|h_1(u)|]$, so~\eqref{eq:monic-prod} gives $(|h_1(u)|/2)^k \le (2|h_1(u)|)^{k-1}\sum_a |A_a|$, i.e.\ $|h_1(u)|\le 2^{2k-1}\sum_a |A_a|$. Hence away from the discrete singular set, $|h_1(u)|\le (2+2^{2k-1})(1+\sum_j |L_j| + \sum_a |A_a|)$; taking $\log^+$ and averaging over $|z|=r$ gives $m(r,h_1(u))\le C_2 W_B(r)$ and $m(r,h_j(u))\le C_3 W_B(r)$.

Since $u_i$ is entire, any pole of $h_j(u_i)$ lies at a zero of $P$ with order $\le j$, so $N(r,h_j(u_i))\le k\overline{N}(r,1/P)$. Summing over $i,j$ gives $B(r) \le M(k+1)k\,\overline{N}(r,1/P) + C_4(\log\max(1,B(r)) + \log r + 1)$ ($C_4\ge 1$). Using $\log x \le x/(2C_4) + \log(2C_4)$ ($x\ge 1$) absorbs $\frac{1}{2}B(r)$ and yields $B(r)\le C_5(\overline{N}(r,1/P) + \log r + 1)$, hence $W_B(r)\le C_6 W_{\overline{N}(\cdot,1/P)}(r)$.
\end{proof}

\begin{proposition}[Zero-free return and linear zero density]\label{prop:P-zeros}
Under the hypotheses of Lemma~\ref{lem:orbit}, $P$ has at least one zero $z_0\in\mathbb{C}$, $P'\not\equiv 0$, and there exist $c_1 > 0$ and $R_1\ge 1$ such that $\overline{N}(r,1/P)\ge c_1 r$ for all $r\ge R_1$.
\end{proposition}

\begin{proof}
If $P$ had no zeros, then $s_0 := P/f^{n+1} = h_k(f)$ would be entire and zero-free with $\overline{N}(r,1/P)\equiv 0$. Proposition~\ref{prop:proximity} on $u_1=f, u_2=\sigma f$ gives $m(r,s_0)\le C(\log r + 1)$ along $r_\nu\to\infty$ outside $\mathcal{E}$. Poisson's estimate on $|z|\le r_\nu/2$ gives $\max_{|z|\le r_\nu/2}\log^+|s_0(z)|\le 3 m(r_\nu,s_0)\le 3C(\log r_\nu + 1)$, so $s_0$ is a zero-free polynomial, hence a constant $c_0\in\mathbb{C}^\times$. Then $f^{n+1}=P/c_0\in K$, contradicting Lemma~\ref{lem:orbit}(2). Thus $P(z_0)=0$ for some $z_0\in\mathbb{C}$, $P'\not\equiv 0$, and the distinct zeros $z_0 + jT$ ($j\in\mathbb{Z}_{\ge 1}$) with $|z_0+jT|\le r/2$ yield $\overline{N}(r,1/P)\ge \frac{\log 2}{8|T|}r$ for $r\ge \max(1, 8(|z_0|+|T|))$.
\end{proof}

In particular, $P'/P\notin\mathbb C(z)$, since it has poles at every point $z_0+jT$.
 
\section{Orbit-determinant exclusion}\label{sec:fullrank}

Since $h_j(f)=x_j/x_0$ for $j<k$, $h_k(f)=P/x_0^{n+1}$, the raw jet field is algebraic over the field of normalized jets (adjoin $x_0$). Thus the latter has transcendence degree $r$. We prove an exclusion that handles both full rank and the periodic first-integral boundary at once.

For $n=1$ and odd $k=2m_0+1$, set
\[
Q_k(u)=\sum_{j=0}^{m_0-1}(-1)^j u^{(j)}u^{(2m_0-j)}
 +\frac{(-1)^{m_0}}{2}(u^{(m_0)})^2,\qquad Q_k(u)'=uu^{(k)}.
\]
The derivative identity follows by telescoping.

\begin{theorem}[Orbit-determinant exclusion]\label{thm:fullrank}
Under Lemma~\ref{lem:orbit} with $k\ge2$, neither $r=k$ nor the simultaneous conditions
$n=1$, $k$ odd, $r=k-1$, $Q_k(f)\in K$ can hold.
\end{theorem}

\paragraph{Why a determinant?}
If the normalized jets are algebraically independent, their distinct monomials cannot satisfy a common periodic-coefficient relation. Consequently, enough translates give a nonzero determinant. At a zero of $P$, nearby translates either mostly stay nonzero (so the product factors supply vanishing) or many of them have the same low root order. In the latter group, the Taylor coefficients depend polynomially on fewer parameters than the number of independent jets. Alternation forces a large additional vanishing order. The single large parameter $D$ below serves to make these alternatives quantitative; the resulting nonzero entire function violates Jensen's formula.

\begin{lemma}[Nonzero orbit determinant]\label{lem:orbit-det}
Let $h_{j_1}(f),\dots,h_{j_s}(f)$ ($1\le j_1<\dots<j_s\le k$) be algebraically independent over $K$, and let $I_s := \{0,\dots,D\}^s$ ($N := (D+1)^s$). There exist $N$ distinct integers $e_1,\dots,e_N\in\mathbb{Z}$ such that, with $u_i := \sigma^{e_i} f$,
\[
  \Delta := \det\!\left(\prod_{t=1}^s h_{j_t}(u_i)^{\alpha_t}\right)_{1\le i\le N,\ \alpha\in I_s} \not\equiv 0 \qquad \text{in } \mathcal{M}.
\]
\end{lemma}

\begin{proof}
Let $v_m := \bigl(\prod_{t=1}^s h_{j_t}(\sigma^m f)^{\alpha_t}\bigr)_{\alpha\in I_s}\in\mathcal{M}^N$ ($m\in\mathbb{Z}$), so $\sigma(v_m) = v_{m+1}$. If $\operatorname{span}_{\mathcal{M}}\{v_m : m\in\mathbb{Z}\}\subsetneq\mathcal{M}^N$, choose a nonzero vector $c\in\mathcal{M}^N$ orthogonal to every $v_m$ of minimal support size, normalized with $c_{\alpha_0}=1$. Then $\sigma(c)-c$ also annihilates every $v_m$ with strictly smaller support, forcing $\sigma(c)=c$, i.e.\ $c_\alpha\in K$. Then $\sum_\alpha c_\alpha v_{0,\alpha}=0$ contradicts the algebraic independence of $h_{j_1}(f),\dots,h_{j_s}(f)$ over $K$. Extracting a basis $v_{e_1},\dots,v_{e_N}$ gives $\Delta\not\equiv 0$.
\end{proof}

\begin{lemma}[Alternating Taylor wedge]\label{lem:wedge}
Let $A(t)$ be an $N\times N$ matrix of analytic germs at $t=0$. Suppose $b$ rows of $A(t)$ admit expansions $A_{i,c}(t) = \sum_{\ell=0}^\infty Q_{c,\ell}(\theta_i)\, t^\ell$ ($\theta_i\in\mathbb{C}^p$, $p\ge 1$) where $Q_{c,\ell}\in\mathbb{C}[T_1,\dots,T_p]$ has total degree $\le \ell$ for all $c,\ell$. Then for every integer $L\ge 1$, $\operatorname{ord}_t(\det A) \ge L\max(0, b - L^p)$. In particular, if $b\ge2$, then $\operatorname{ord}_t(\det A)>\frac14 b(b/2)^{1/p}$.
\end{lemma}

\begin{proof}
Expand each parametrized row as a linear combination over $\beta\in\mathbb{N}^p$ of $\theta_i^\beta$ times a row vector divisible by $t^{|\beta|}$. By multilinearity and alternation of $\det$, any term repeating $\beta$ vanishes, while nonparametrized rows have $t$-order $\ge 0$. Among $b$ distinct $\beta\in\mathbb{N}^p$, at most $L^p$ satisfy $|\beta| < L$, so at least $\max(0, b-L^p)$ satisfy $|\beta|\ge L$. This expansion can be taken modulo any finite power of $t$, so the argument involves only finite sums. Taking $L=\lfloor(b/2)^{1/p}\rfloor$, we have $L^p\le b/2$ and $L>(b/2)^{1/p}/2$, giving the second bound.
\end{proof}

For $d\in\mathbb{Z}$ and $j\ge 0$, define $\mathcal{D}_{d,j}(\sum_{\ell\ge 0} W_\ell t^\ell) := \sum_{\ell\ge 0} (d+\ell)_j W_\ell t^\ell$, where $(x)_j = x(x-1)\cdots(x-j+1)$ ($(x)_0=1$), so $t^j (t^d W)^{(j)} = t^d \mathcal{D}_{d,j}(W)$.

\begin{lemma}[High-root uniqueness]\label{lem:high-root}
If $u,v$ are entire solutions of $u^n u^{(k)} = P = v^n v^{(k)}$ ($P\not\equiv 0$) at $a\in\mathbb{C}$ with $\operatorname{ord}_a u \ge k$ and $\operatorname{ord}_a v \ge k$, then $u = \zeta v$ for a constant $\zeta\in\mathbb{C}$ with $\zeta^{n+1}=1$.
\end{lemma}

\begin{proof}
Since $(d_u)_k > 0$, $\operatorname{ord}_a P = (n+1)d_u - k = (n+1)\operatorname{ord}_a v - k$, so $\operatorname{ord}_a u = \operatorname{ord}_a v =: d\ge k$. Write $u(a+t) = \alpha t^d U(t)$ and $v(a+t) = \beta t^d V(t)$ with $U(0)=V(0)=1$. Leading coefficients give $(\alpha/\beta)^{n+1}=1$ and $U^n \mathcal{D}_{d,k}(U) = V^n \mathcal{D}_{d,k}(V)$. Inductively for $\ell\ge 1$, the $t^\ell$-coefficient gives $((d+\ell)_k + n(d)_k)(U_\ell - V_\ell) = 0$, forcing $U_\ell = V_\ell$, hence $u = \zeta v$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fullrank}]
In either case take $s=r\in\{k,k-1\}$ (so $s\ge2$) and choose $s$ algebraically independent normalized jets, indexed by $j_1<\cdots<j_s$. For a large integer $D$ put $I_s=\{0,\ldots,D\}^s$, $N=(D+1)^s$.
The column weights $w(\alpha)=\sum_tj_t\alpha_t\le k^2D$ satisfy $\sum_\alpha w(\alpha)\le k^2DN$. Lemma~\ref{lem:orbit-det} gives $N$ distinct translates and a nonzero determinant $\Delta$. Put
\[
 \Phi=\left(\prod_{i=1}^{N}s(u_i)\right)^{3k^2D}\Delta\not\equiv0.
\]
If $P(a)\ne 0$, then every $u_i(a)\ne 0$ and $\Phi$ is analytic at $a$. Fix any zero $a\in\mathbb{C}$ of $P$ with $p_a := \operatorname{ord}_a P \ge 1$, put $t := z-a$, and let $d_i := \operatorname{ord}_a u_i \ge 0$. Then $\operatorname{ord}_a s(u_i) = p_a - (n+1)d_i$ is $\ge 1$ if $d_i=0$, $\ge -(k-1)$ if $1\le d_i < k$, and $= -k$ if $d_i\ge k$. Let $B := \#\{i : 1\le d_i < k\}$ and $C := \#\{i : d_i\ge k\}$. Lemmas~\ref{lem:high-root} and~\ref{lem:orbit}(2) give $C\le 1$, so $S := \sum_{i=1}^{N} \operatorname{ord}_a s(u_i)$ satisfies $S \ge -k N$ and $S \ge N - k B - (k+1)C$. Multiplying column $\alpha$ of the determinant matrix by $t^{w(\alpha)}$ gives an analytic matrix $A(t)$ with $\operatorname{ord}_a\Delta \ge \operatorname{ord}_t(\det A) - k^2 D N$.

\emph{Case 1 ($B\le N/(2k)$):} We have $S\ge N/2-(k+1)$, whence
\[
 \frac{\operatorname{ord}_a\Phi}{k^2DN}\ge
 \frac12-\frac{3(k+1)}{N}>0
\]
for sufficiently large $D$.

\emph{Case 2 ($B>N/(2k)$):} Pigeonholing over $1\le d<k$ supplies a group of size $b>N/(2k^2)$. Write $P(a+t) = t^{n d + g} P_0(t)$ ($g := p_a - nd \ge 0$), $u_i(a+t) = \alpha_i t^d W_i(t)$ ($W_i(0)=1$), and $q := k - d - 1\ge 0$. Defining $\mathcal{W}\in\mathbb{C}[\theta_0,\dots,\theta_q][[t]]$ recursively by $\mathcal{W}_0 := 1$, $\mathcal{W}_\ell := \theta_\ell$ ($1\le\ell\le q$), and $\mathcal{W}_\ell := [t^{\ell-q-1}](\theta_0 t^g P_0(t) \mathcal{W}(t)^{-n}) / (d+\ell)_k$ ($\ell\ge q+1$), induction preserves $\deg_\theta \mathcal{W}_\ell \le \ell$. Specializing $\theta_0 = \alpha_i^{-(n+1)}$ and $\theta_\ell = [t^\ell]W_i$ ($1\le\ell\le q$) recovers $W_i$, so $t^j h_j(u_i)(a+t) = (\mathcal{D}_{d,j} W_i)/W_i$ and its monomials satisfy Lemma~\ref{lem:wedge} with $p_0=k-d$ parameters. 
When $s=k$ this gives $p_0\le s-1$. When $s=k-1$ and $d\ge2$, the same inequality holds. For $s=k-1$ and $d=1$, all translates satisfy $Q_k(u_i)=Q_k(f)=Q\in K$, with $Q$ entire. This reduces the number of parameters by one. Indeed, evaluating the first integral at $a$ kills its $j=0$ term. If $k=3$, $-\alpha_i^2/2=Q(a)\ne0$ fixes $\theta_0=\alpha_i^{-2}$ across the group. If $k\ge5$, division by $\alpha_i^2$ gives
\[
\begin{split}
(k-2)!W_{i,k-3}={}&-Q(a)\theta_0+
\sum_{j=2}^{m_0-1}(-1)^j j!(2m_0-j)!\theta_{j-1}\theta_{2m_0-j-1}\\
&+\frac{(-1)^{m_0}}2(m_0!)^2\theta_{m_0-1}^2.
\end{split}
\]
Here $\theta_0=\alpha_i^{-2}$ and $\theta_j=W_{i,j}$ for $1\le j\le k-2$, $j\ne k-3$. The eliminated coefficient has polynomial degree at most $2\le k-3$, so the grading survives the recursive construction. In either subcase $p_0\le s-1$.

As $D\to\infty$, for large $D$ we have $b\ge2$ and the Taylor wedge gives the uniform bound
\[
 \operatorname{ord}_t(\det A)>\tfrac14 b(b/2)^{1/p_0}
 \ge c_{k,s}N^{1+1/(s-1)}
\]
for all sufficiently large $D$, since $p_0\le s-1$ and $b>N/(2k^2)$, with $c_{k,s}>0$ depending only on $k,s$. Because $S\ge-kN$,
\[
 \frac{\operatorname{ord}_a\Phi}{DN}>
 c_{k,s}\frac{N^{1/(s-1)}}{D}-3k^3-k^2\longrightarrow+\infty .
\]
Both cases have bounds independent of $a$. Hence one sufficiently large $D$ gives $\operatorname{ord}_a\Phi>0$ at every zero of $P$.

Thus $\Phi$ extends to a nonzero entire function $\widetilde{\Phi}$ vanishing at every zero of $P$. By Proposition~\ref{prop:proximity}, $m(r,\widetilde{\Phi}) \le C_1 W_{\overline{N}(\cdot,1/P)}(r)$ for $r\ge R_0$ outside $\mathcal{E}$. By Jensen's formula and Proposition~\ref{prop:P-zeros}, $c_1 r \le \overline{N}(r,1/P) \le N(r, 1/\widetilde{\Phi}) \le m(r,\widetilde{\Phi}) + O(1) \le C_2\log\overline{N}(r,1/P) + C_3$ for large $r\notin\mathcal{E}$, contradiction.
\end{proof}

\section{Unified global rank-one exclusion}\label{sec:rankone}

We first record separable derivation compatibility and the Laurent charts used in the rank-one argument.

\begin{lemma}[Separable derivation compatibility]\label{lem:sep-deriv}
Let $F/L$ be an algebraic field extension in characteristic zero, $\delta$ a derivation on $F$, $(\mathcal{P},\mathcal{D})$ a differential field, and $\iota\colon F\hookrightarrow\mathcal{P}$ a field embedding. If $\mathcal{D}(\iota(a)) = \iota(\delta(a))$ for all $a\in L$, then $\mathcal{D}(\iota(z)) = \iota(\delta(z))$ for all $z\in F$.
\end{lemma}

\begin{proof}
For the monic minimal polynomial $Q(T)\in L[T]$ of $z\in F$, applying $\iota$ to $\delta(Q(z))=0$ and subtracting $\mathcal{D}(\iota(Q(z)))=0$ yields $\iota(Q'(z))(\iota(\delta z) - \mathcal{D}(\iota z)) = 0$, with $Q'(z)\ne 0$.
\end{proof}

\begin{lemma}[Tame DVR Laurent embedding]\label{lem:tame-dvr}
Let $k_0$ be a field of characteristic zero, $F_0 := \overline{k_0}$, and $\mathcal{V}$ a discrete valuation ring containing $k_0$ with maximal ideal $(\pi)$, normalized valuation $v$, and residue field $\kappa = \mathcal{V}/(\pi)$ finite over $k_0$. Fix a $k_0$-embedding $j_0\colon\kappa\hookrightarrow F_0$ and $\alpha\in\mathcal{V}\setminus\{0\}$ with $e := v(\alpha)\ge 1$. Then there exists a field embedding $\iota\colon\operatorname{Frac}(\mathcal{V})\hookrightarrow F_0((u))$ fixing $k_0$ such that $\iota(\alpha)=u^e$, $\iota(\mathcal{V})\subseteq F_0[[u]]$, $\operatorname{ord}_u(\iota(z))=v(z)$ for all $z\in\operatorname{Frac}(\mathcal{V})^\times$, and $[u^0](\iota(z)) = j_0(\bar{z})$ for all $z\in\mathcal{V}$.

In particular, if $\bar{k}$ is algebraically closed of characteristic zero and $F/\bar{k}(X)$ is finite, there exist ramified $\bar{k}$-embeddings $j_0, j_\infty, j_a\colon F\hookrightarrow\bar{k}((t))$ ($a\in\bar{k}$) with $j_0(X)=t^{e_0}$, $j_\infty(X)=t^{-e_\infty}$, and $j_a(X)=a+t^{e_a}$ ($e_0,e_\infty,e_a\ge 1$).
\end{lemma}

\begin{proof}
By the Primitive Element Theorem, $\kappa = k_0(\bar{\gamma})$ with separable minimal polynomial $Q\in k_0[T]$. Newton iteration in the $\pi$-adic completion $\widehat{\mathcal{V}}$ lifts $\bar{\gamma}$ to a root $\gamma\in\widehat{\mathcal{V}}$ of $Q$, giving a $k_0$-section $\kappa\hookrightarrow\widehat{\mathcal{V}}$ and $\widehat{\mathcal{V}}\cong\kappa[[\pi]]\hookrightarrow F_0[[\pi]]$. Under this map, $\alpha \mapsto c_e \pi^e(1 + w)$ ($c_e\in F_0^\times$, $w\in\pi F_0[[\pi]]$); picking $\beta_0^e = c_e$, the binomial series $u := \beta_0 \pi \sum_{\nu=0}^\infty \binom{1/e}{\nu} w^\nu$ satisfies $u^e = c_e\pi^e(1+w)$ and identifies $F_0[[\pi]] = F_0[[u]]$, yielding $\iota$. For the particular claim, the integral closure $A$ of the PID $\bar{k}[X]$ in $F$ is a finite $\bar{k}[X]$-module (via the separable trace pairing), so localizing $A$ at a maximal ideal over $(X)$ or $(X-a)$ (using the PID $\bar k[X^{-1}]$ and its normalization for infinity) yields a DVR with residue field $\bar{k}$.
\end{proof}

\begin{theorem}[Unified global rank-one exclusion]\label{thm:rankone}
Let $k_0\in\{K,K(z)\}$, let $E_0\subseteq\mathcal M$ be a differential field containing $k_0$, let $n\ge 1$ and $k\ge 2$ be integers, and let $P\in K^\times$ satisfy $P'/P\notin\mathbb C(z)$. If $x\in E_0$ is transcendental over $k_0$ and satisfies $x^n \partial^k x = P$, then $u := \partial x$ is not algebraic over $k_0(x)$. In particular, under Lemma~\ref{lem:orbit} with $n\ge 1$ and $k\ge 2$, we cannot have $r = \operatorname{trdeg}_K E = 1$.
\end{theorem}

Suppose for contradiction that $u = \partial x$ is algebraic over $k_0(x)$. Let $\bar{k}$ be the algebraic closure of $k_0$ in $\overline{E_0}$, and embed $\bar k$ in $\bar k_1=\overline{K(z)}$ inside $\overline{\mathcal M}$. Set $L := \bar{k}(X) \cong \bar{k}(x)$ and let $F/L$ be a finite Galois closure of $L(u)/L$ inside $\overline{E_0}$. The derivation preserves $L(u)$: it sends $X$ to $u$, and differentiating the separable minimal polynomial of $u$ over $L$ expresses $u'$ in $L(u)$. By separability it also preserves $F$. Put $\delta:=\partial|_F$. Every $\sigma\in\operatorname{Gal}(F/L)$ defines $\delta_\sigma := \sigma\circ\delta\circ\sigma^{-1}$ on $F$ extending $\partial|_{\bar{k}}$ with $\delta_\sigma(X) = \sigma(u)$ and $\delta_\sigma^{k-1}(\sigma(u)) = P/X^n$.

On $\bar{k}((t))$, let $\theta(\sum_\nu g_\nu t^\nu) := \sum_\nu \nu g_\nu t^\nu$ and $D_v(y) := y^\partial + v\cdot \theta(y)$. Note:
\begin{enumerate}
  \item[(B1)] if $\operatorname{ord}_t(v) < 0$ and $\operatorname{ord}_t(y)\ne 0$, then $\operatorname{ord}_t(D_v y) = \operatorname{ord}_t(v) + \operatorname{ord}_t(y)$ (and if $\operatorname{ord}_t(y)<0$, $\operatorname{ord}_t(D_v^m y) = \operatorname{ord}_t(y) + m\operatorname{ord}_t(v) < 0$ for all $m\ge 0$);
  \item[(B2)] if $v,y\in\bar{k}[[t]]$, then $D_v y\in\bar{k}[[t]]$ and $[t^0](D_v y) = ([t^0] y)'$;
  \item[(B3)] by Lemma~\ref{lem:sep-deriv}, for any $\sigma\in\operatorname{Gal}(F/L)$ and chart $j\colon F\hookrightarrow\bar{k}((t))$ of Lemma~\ref{lem:tame-dvr} with $y_0 := j(\sigma(u))$, $D_v\circ j = j\circ\delta_\sigma$ on $F$ when $j(X)=a+t^e$ and $v=e^{-1}t^{-e}(y_0-a')$, when $j(X)=t^{-e}$ and $v=-e^{-1}t^e y_0$, and when $j(X)=t^e$ and $v=e^{-1}t^{-e}y_0$.
\end{enumerate}

\paragraph{The global trace argument.}
Here $X$ represents the position variable, not the original complex coordinate $z$. We examine the rational trace of $u/X$ at every algebraic place of $\bar k(X)$. At nonzero finite places it has no pole, and at infinity it is regular. It follows that its constant Laurent coefficients at $0$ and $\infty$ are the same. The infinity recurrence will put this coefficient in $\mathbb C(z)$; the zero recurrence will express it in terms of $P'/P$. Since $P$ has periodically repeated zeros, the latter cannot be rational in $z$. This is the intended contradiction.

\begin{lemma}[Local behavior at $a\in\bar{k}^\times$ and at $\infty$]\label{lem:rankone-places}
Let $\sigma\in\operatorname{Gal}(F/L)$ and $k\ge 2$, $n\ge 1$.
\begin{enumerate}
  \item At any $a\in\bar{k}^\times$ with $j_a(X)=a+t^e$, $j_a(\sigma(u/X))\in\bar{k}[[t]]$.
  \item At $\infty$ with $j_\infty(X)=t^{-e}$, $j_\infty(\sigma(u/X))\in\bar{k}[[t]]$, and its constant coefficient lies in $\mathbb C(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Put $y_0 = j_a(\sigma(u))$ and $v = e^{-1}t^{-e}(y_0 - a')$, so $D_v^{k-1}(y_0) = P/(a+t^e)^n \in\bar{k}[[t]]$. If $\operatorname{ord}_t(y_0) < 0$, then $\operatorname{ord}_t(v) = \operatorname{ord}_t(y_0)-e < 0$, so (B1) gives $\operatorname{ord}_t(D_v^{k-1} y_0) < 0$, contradiction. Hence $y_0\in\bar{k}[[t]]$ and $j_a(\sigma(u/X))\in\bar{k}[[t]]$.

(2) Put $y_0 = j_\infty(\sigma(u))$, $v = -e^{-1}t^e y_0$, and $h_m := t^e D_v^m(t^{-e})$, so $D_v^{k-1}(y_0) = P t^{ne}$. If $\operatorname{ord}_t(y_0) < -e$, then $\operatorname{ord}_t(v) < 0$ and (B1) contradicts $\operatorname{ord}_t(D_v^{k-1} y_0) = ne$. Thus $v\in\bar{k}[[t]]$, $h_1 = t^e y_0 = j_\infty(\sigma(u/X))\in\bar{k}[[t]]$, and $h_{m+1} = D_v(h_m) + h_1 h_m \in\bar{k}[[t]]$. Setting $A_m := [t^0] h_m\in\bar{k}$, (B2) gives $A_0 = 1$, $A_m' = A_{m+1} - A_1 A_m$, and $A_k = [t^0](P t^{(n+1)e}) = 0$. The constants of $\bar k_1$ are $\mathbb C$: the minimal polynomial of an algebraic constant over $K(z)$ has constant coefficients, by differentiation and minimality, and $\mathbb C$ is algebraically closed. In $\bar k_1$ define
\[
 c_j=\sum_{i=j}^{k-1}\frac{(-z)^{i-j}}{(i-j)!}A_i.
\]
The recurrence gives $c_j'=-A_1c_j$, and binomial inversion gives $\sum_{j=0}^{k-1}z^jc_j/j!=1$. Choose $c_{j_0}\ne0$. All ratios $c_j/c_{j_0}=\gamma_j$ are constants, so $c_{j_0}p(z)=1$ for $p(Z)=\sum_j\gamma_jZ^j/j!\in\mathbb C[Z]\setminus\{0\}$. Differentiation gives $A_1=p'(z)/p(z)\in\mathbb C(z)$.
\end{proof}

\begin{lemma}[Falling-factorial nonresonance for $k\ge 3$]\label{lem:gamma-nonres}
Let $k\ge 3$ and $d_*\ge 2$ be integers with $d_*\nmid k$, and put $\alpha := k/d_*$. For every rational number $\gamma\in(0,1)$, $(\alpha+\gamma)_k + (d_* - 1)(\alpha)_k\ne 0$.
\end{lemma}

\begin{proof}
Suppose $(x)_k=-(d_*-1)(\alpha)_k$, where $x=\alpha+\gamma$. If $a/b$ is in lowest terms, the reduced denominator of $(a/b)_k$ is $b^k$, as every $a-jb$ is coprime to $b$. The denominator $b$ of $\alpha$ divides $d_*$, so multiplication by $d_*-1$ does not change $b^k$. Thus $x$ has the same denominator $b\ge2$. Write $\alpha=m+\theta$ with $m=\lfloor\alpha\rfloor$ and $0<\theta<1$. Opposite signs of the products force $x=m+1+\delta$, $0<\delta<\theta$ (same interval would give the same sign). Since both fractional parts have denominator $b$, we have $b\ge3$ and $d_*\theta\ge2$. Consequently $d_*\ge3$, $k=d_*m+d_*\theta\ge2m+3$ (also for $m=0$ since $k\ge3$).

Put $n_0=k-1-m$, so $n_0-1\ge m+1$. Pairing the positive and negative factors, and dropping factors $(j-\delta)/(j+1-\theta)<1$ for $j>m+1$, yields
\[
\frac{|(x)_k|}{|(\alpha)_k|}
\le\frac{m+1+\delta}{1-\theta}
\prod_{i=0}^m\frac{(i+\delta)(i+1-\delta)}{(i+\theta)(i+2-\theta)}.
\]
Each paired factor is less than $(i+1)/(i+2)$: after cross-multiplication the difference is
\[
(i+1)\theta(2-\theta)-(i+2)\delta(1-\delta)
\ge(i+1)\big[(\theta-\delta)(2-\theta-\delta)+\delta^2\big]>0.
\]
Using this for $i\ge1$ telescopes to $2/(m+2)$. Keeping the $i=0$ factor and using $\delta(1-\delta)\le1/4$ gives the strict upper bound $1/[2\theta(1-\theta)(2-\theta)]$.

Finally set $v=1/d_*$ and $u=1-\theta\in[v,1-v]$. Then
\[
\theta(1-\theta)(2-\theta)=u-u^3\ge v-v^3,
\]
since $(u-v)(1-u^2-uv-v^2)\ge0$ by $u\le1-v$. The ratio is therefore strictly less than $d_*^3/[2(d_*^2-1)]<d_*-1$: the last inequality follows from
$2(d_*-1)(d_*^2-1)-d_*^3=d_*^2(d_*-3)+(d_*-1)^2+1>0$. This contradicts the assumed equality.
\end{proof}

\paragraph{Reading the zero-place computation.}
In the chart $X=t^e$, the leading balance in the differential equation first fixes the step $s=e-\operatorname{ord}_t(u)$, so successive derivatives have leading exponents $e-js$. The next task is to extract the constant coefficient of $u/X$, not its leading pole. For $k\ge3$ the nonresonance lemma precisely excludes all corrections at the intervening orders $0<\ell<s$. At order $s$ the derivative of the leading coefficient enters for the first time, yielding the desired logarithmic derivative of $P$. At second order there is one genuine intermediate resonance, but it occurs too late to contribute twice to the target coefficient.

\begin{proposition}[Unified zero-branch slope balance and residue identity]\label{prop:zero-branch}
Let $n\ge 1$, $k\ge 2$, $\sigma\in\operatorname{Gal}(F/L)$, $j_0(X)=t^e$ ($e\ge 1$), $y_0 := j_0(\sigma(u))$, and $s := e - \operatorname{ord}_t(y_0)$. Then:
\begin{enumerate}
  \item $s > 0$, $s\nmid e$, and $k s = (n+1)e$ (in particular $(n+1)\nmid k$; hence $n=1$ already excludes all even $k\ge 2$);
  \item setting $B_0 := [t^e] y_0 = [t^0](j_0(\sigma(u/X)))\in\bar{k}$, we have
  \begin{equation}\label{eq:zero-res}
    \bigl((n+1)(k-1) - 2k\bigr)\, B_0 = (k-1)\frac{P'}{P}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Set $v := e^{-1}t^{-e}y_0$ and $D := D_v$, so $D(t^e)=y_0$, $D^k(t^e) = P t^{-ne}$, and $\operatorname{ord}_t(v) = -s$.

(1) If $s\le 0$, (B2) contradicts $\operatorname{ord}_t(D^k(t^e)) = -ne < 0$. If $y\in\bar k[[t]]$, then $\theta(y)\in t\bar k[[t]]$, so $\operatorname{ord}_t(Dy)>-s$. Thus any $y\in\bar{k}((t))$ with $\operatorname{ord}_t(Dy)\le -s$ has $\operatorname{ord}_t(y)<0$ and $\operatorname{ord}_t(Dy)=\operatorname{ord}_t(y)-s$ by (B1), so $\operatorname{ord}_t(D^m y)\ne -qs$ for all $y\in\bar{k}[[t]]$ and $q\ge 1$. If $e = as$ ($a\ge 1$), $y=t^e, m=k, q=na$ contradicts $\operatorname{ord}_t(D^k(t^e))=-nas$. Thus $s\nmid e$, and (B1) gives $e - ks = -ne$, i.e.\ $ks = (n+1)e$. If $(n+1)\mid k$, say $k=(n+1)q_0$, then $e=q_0 s$, contradiction.

(2) Write $v=\sum_{\ell\ge0}\lambda_\ell t^{-s+\ell}$, with $\lambda=\lambda_0\ne0$, and put $\alpha=e/s=k/(n+1)\notin\mathbb Z$. Decompose $D=\sum_{\ell\ge0}\Delta_\ell$, where
\[
 D_0=\Delta_0=\lambda t^{-s}\theta,\qquad
 \Delta_\ell=\lambda_\ell t^{-s+\ell}\theta+\mathbf1_{\{\ell=s\}}\partial
 \quad(\ell\ge1).
\]
Each $\Delta_\ell$ shifts $t$-degree by $-s+\ell$. Hence the coefficient of $t^{-ne+L}$ in $D^k(t^e)$ is the finite sum over all compositions $\ell_1+\cdots+\ell_k=L$ of the corresponding compositions of the operators. At $L=0$, since
$D_0^j(at^q)=a(\lambda s)^j(q/s)_j t^{q-js}$, we get
\[
 P=(\lambda s)^k(\alpha)_k,\qquad k\lambda'/\lambda=P'/P.
\]
For $1\le L\le s$, if every composition with at least two positive entries contains a zero operator, the coefficient equation is simply
\[
 0=[t^{-ne+L}]\sum_{j=0}^{k-1}D_0^{k-1-j}\Delta_LD_0^j(t^e).
\]
Write $\gamma=L/s$. The $\lambda_L$ part of this first variation is
\[
 (\lambda s)^{k-1}(\lambda_L s)
 \sum_{j=0}^{k-1}(\alpha)_{j+1}(\alpha+\gamma-j-1)_{k-1-j}.
\]
Indeed, apply the displayed formula for $D_0^j$ on either side of $\Delta_L$. With $H_j=(\alpha)_{j+1}(\alpha+\gamma-j)_{k-j}$, the summand equals $(H_j-H_{j+1})/(\gamma+1)$; telescoping and $k=(n+1)\alpha$ give
\[
 \sum_{j=0}^{k-1}(\alpha)_{j+1}(\alpha+\gamma-j-1)_{k-1-j}
 =\frac{\alpha}{\gamma+1}\big((\alpha+\gamma)_k+n(\alpha)_k\big).
\]
For $L<s$, the $\partial$ term is absent. Thus strong induction using Lemma~\ref{lem:gamma-nonres} forces $\lambda_L=0$ for all $1\le L<s$ when $k\ge3$. When $k=2$, the resonance polynomial equals
$(\gamma+1)(\gamma-2(n-1)/(n+1))$. Its only interior root for the admissible integers $n\ge2$ occurs at $n=2$, $L=e=2s/3$. Even this exceptional operator cannot appear twice in a composition of any $L\le s$, because $2e>s$. The same induction thus establishes the first-variation equation at every $L\le s$ (the exceptional coefficient need not vanish).

At $L=s$, the sum of the $\lambda_s$ terms simplifies to
$(\lambda s)^{k-1}(\lambda_s s)(\alpha)_{k-1}\sum_{j=0}^{k-1}(\alpha-j)$.
The $\partial$ terms sum to
$(\lambda s)^{k-1}(\alpha)_{k-1}(\lambda'/\lambda)\sum_{j=0}^{k-1}j$,
by differentiating the coefficient of $D_0^j(t^e)$ and using
$(\alpha)_j(\alpha-j)_{k-1-j}=(\alpha)_{k-1}$.
Dividing by the nonzero factor $(\lambda s)^{k-1}(\alpha)_{k-1}/2$ gives
\[
 0=k(\lambda_s s)(2\alpha-k+1)+k(k-1)\lambda'/\lambda.
\]
Since $\lambda_s s=B_0/\alpha$, substitution gives~\eqref{eq:zero-res}, without dividing by its prefactor.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rankone}]
The Galois trace $T_F:=\sum_\sigma\sigma(u/X)\in\bar k(X)$ has no poles except possibly at $0$ and is regular at infinity, by Lemma~\ref{lem:rankone-places}. Hence $T_F=X^{-d}P_{\rm num}(X)$ with $\deg P_{\rm num}\le d$, and its constant terms in the zero and infinity charts agree:
\[
 \sum_\sigma B_{0,\sigma}=[X^d]P_{\rm num}=\sum_\sigma A_{1,\sigma}\in\mathbb C(z).
\]
Summing~\eqref{eq:zero-res} therefore puts $|\operatorname{Gal}(F/L)|(k-1)P'/P$ in $\mathbb C(z)$, a contradiction (also when the coefficient of $B_0$ vanishes).
\end{proof}

\section{A regular pole divisor}\label{sec:divisor}

Let $K_0\in\{K,K(z)\}\subseteq E$, with $x_0$ transcendental over $K_0$ and $r_0=\operatorname{trdeg}_{K_0}E$. There exists a DVR $\mathcal O$ of $E$ containing $K_0$, with $v(x_0)<0$, whose residue field $\kappa$ has transcendence degree $r_0-1$ over $K_0$ and is finite over $K_0(\overline{x_i/x_j}:0\le i\le m)$ for some $j$ with $v(x_j)=\min_i v(x_i)$.

Indeed, dominate $K_0[x_0^{-1}]_{(x_0^{-1})}$ by a valuation ring of $E$. Choose a nonzero $x_j$ of least valuation, so $A=K_0[1/x_j,x_i/x_j:0\le i\le m]$ lies in that valuation ring but $x_0$ does not. Since $x_i=(x_i/x_j)/(1/x_j)$, $\operatorname{Frac}(A)=E$. The normalization $B$ of $A$ in $E$ is finite over $A$ (finitely generated domains over a field have finite normalization), and $x_0\notin B$. A Noetherian normal domain is the intersection of its localizations at height-one primes, so some such localization $\mathcal O=B_{\mathfrak q}$ excludes $x_0$. As $x_i/x_j\in A$, $j$ is still of least valuation in $\mathcal O$, and $1/x_j$ has positive valuation. The affine dimension formula gives $\operatorname{trdeg}_{K_0}\kappa=r_0-1$. Finiteness of $B/A$ gives finiteness of $\kappa/\operatorname{Frac}(A/(\mathfrak q\cap A))$; the latter field is generated by the indicated ratios because $1/x_j$ vanishes.
\begin{proposition}[Poles of $x_0$ are regular for $D$]\label{prop:poles}
For the DVR just constructed, write $\pi$ for a uniformizer. Then $v(x_0)=\min_{0\le i\le m}v(x_i)$, $D\mathcal{O}\subseteq\mathcal{O}$ and $D\pi\in\pi\mathcal{O}$.
\end{proposition}

\begin{proof}
Let $\kappa$ be the residue field. Put $a:=v(x_0)<0$, $e:=-\min_iv(x_i)\ge -a$ and $y_i:=\pi^ex_i\in\mathcal{O}$; at least one $y_i$ is a unit. Since $\mathcal{O}$ is essentially of finite type over $K_0$, the poles of $D\mathcal{O}$ are bounded: take a common pole bound on finitely many algebra generators of the normalization, then use the product and quotient rules, since the localized denominators are units and $D(K_0)\subseteq K_0$. Hence there is a least integer $\sigma$ with $D':=\pi^\sigma D$ mapping $\mathcal{O}$ into $\mathcal{O}$, and then $D'\mathcal{O}\not\subset\pi\mathcal{O}$. Choose $c\in K_0$ with $\partial c\ne0$ (e.g.\ $c=e^{2\pi i z/T}\in K\subseteq K_0$). As $c,\partial c$ are units and $D'c=\pi^\sigma\partial c\in\mathcal{O}$, we get $\sigma\ge0$.

\emph{Case 1: $D'\pi$ is a unit.} If $g=\pi^bu$ with $b\ne0$ and $u\in\mathcal{O}^\times$, then $D'g=b\pi^{b-1}(D'\pi)u+\pi^bD'u$ has valuation exactly $b-1$, so $v(Dg)=v(g)-\sigma-1$. Applying this $k$ times, starting from $x_0$, gives $v(D^kx_0)=a-k(\sigma+1)<0$. But $D^kx_0=P/x_0^n$ has valuation $-na>0$, a contradiction.

\emph{Case 2: $D'\pi=h\pi$ with $h\in\mathcal{O}$.} Then $D'$ preserves $\pi\mathcal{O}$ and induces a derivation $d\ne0$ of $\kappa$. From $Dx_i=x_{i+1}$ ($i<m$) and $Dx_m=P/x_0^n$,
\[
  D'y_i=e\,h\,y_i+\pi^\sigma y_{i+1}\quad(i<m),\qquad D'y_m=e\,h\,y_m+\pi^{\sigma+e}P/x_0^n,
\]
and the last term lies in $\pi\mathcal{O}$ (as $\sigma+e-na\ge 2$). With $\lambda:=e\bar h$ this reads $d\bar y_i=\lambda\bar y_i+\delta_{\sigma,0}\,\bar y_{i+1}$ and $d\bar y_m=\lambda\bar y_m$.

If $\sigma>0$, then $d$ kills $K_0$ and all ratios $\bar y_i/\bar y_j$ with $\bar y_j\ne0$. Use the chosen $j$ from the DVR construction. Since $\bar y_j\ne0$, its residue field is finite separable over $K_0(\bar y_i/\bar y_j)$, forcing $d=0$, a contradiction.

So $\sigma=0$. If $\bar y_0=0$, the displayed relations give successively $\bar y_1=\dots=\bar y_m=0$, although some $y_i$ is a unit. Hence $\bar y_0\ne0$, that is, $a=-e$.
\end{proof}

\section{Unified intermediate-rank reduction}\label{sec:intermediate}

\begin{theorem}\label{thm:intermediate}
Let $K_0\in\{K,K(z)\}\subseteq E$, with $x_0$ transcendental over $K_0$ and $2\le r_0:=\operatorname{trdeg}_{K_0}E\le m=k-1$. Under the no-return hypotheses of Lemma~\ref{lem:orbit}, necessarily $n=1$, $k$ is odd, and $r_0=k-1$.
\end{theorem}

\paragraph{Why work at a pole divisor?}
The scaled jets are regular at the chosen divisor even though $x_0$ has a pole. The equation gives a forcing term of higher order than these scaled jets. We exploit the first nonzero forcing order inside a finite quotient of the local ring, without choosing an analytic branch or taking a completion.

\subsection*{Constant leading jets and the first nonlinear term}
Choose the DVR of Proposition~\ref{prop:poles}; write $v(x_0)=-e$, $h=D\pi/\pi\in\mathcal O$. If $K_0=K$, adjoin a transcendental $\tau$ with $D\tau=1$; if $K_0=K(z)$, set $\tau=z$. Independently adjoin a transcendental $w$ with $Dw=-hw$ and localize the polynomial ring in the adjoined variables over $\mathcal O$ at $(\pi)$. The resulting Gauss DVR $\mathcal O_1$ has residue field $\kappa_1=\kappa(\tau,\bar w)$, where $\kappa(\tau)=\kappa$ in the second case. The derivation preserves the ring and its maximal ideal, by the quotient rule, and induces $d$ on $\kappa_1$. Since $w$ is a unit, $s=w\pi$ is a uniformizer with $Ds=0$. Put $\epsilon=s^e$, $H=(n+1)e$ and
\[
 Y_i=\epsilon x_i,\qquad
 z_i=\sum_{j=i}^m\frac{(-\tau)^{j-i}}{(j-i)!}Y_j,
 \qquad b_i(t)=\frac{(-t)^{m-i}}{(m-i)!}.
\]
All $Y_i,z_i$ are integral, $Y_0$ is a unit and binomial cancellation gives
\begin{equation}\label{eq:dz}
 Dz_i=s^H P b_i(\tau)/Y_0^n.
\end{equation}
In particular $d\bar z_i=0$. Write $\bar z=(\bar z_0,\ldots,\bar z_m)$. Binomial inversion gives $K(\tau,\bar z)=K(\tau,\bar Y)$ and $\bar Y_0=\sum_j\bar z_j\tau^j/j!$. The residue description of Section~\ref{sec:divisor} makes $\kappa(\tau)$ finite over the field generated by the ratios $\bar Y_i/\bar Y_0$ over $K(\tau)$, with transcendence degree $r_0-1$. Since $\bar Y_0=\bar w^e\overline{\pi^e x_0}$ is transcendental over $\kappa(\tau)$, and $\bar w$ is algebraic over $\kappa(\tau,\bar Y_0)$ of degree at most $e$, $\kappa_1$ is finite over $K(\tau,\bar z)$ and both have transcendence degree $r_0$ over $K(\tau)$.

We use the elementary fact that in a differential extension of a field $B$ with constants $\mathbb C$, its constants are linearly disjoint from $B$ over $\mathbb C$. Indeed a shortest relation among $\mathbb C$-linearly independent elements of $B$ with constant coefficients, divided by its first element of $B$ and differentiated, gives a shorter relation among $\mathbb C$-linearly independent derivatives of the other ratios: any $\mathbb C$-linear relation among those derivatives integrates to a constant in $\ker(\partial|_B)=\mathbb C$ and contradict the original independence. Moreover, if constant elements $c_i,y$ satisfy $y$ algebraic over $B(c)$, clear denominators in a nonzero polynomial relation in $y$, expand its coefficients in a $\mathbb C$-basis of a finite-dimensional $\mathbb C$-subspace of $B$, and apply this disjointness. At least one resulting relation in $y$ has a nonzero coefficient in $\mathbb C[c]$ (evaluate the coefficients at $c$ before choosing it), so $y$ is algebraic over $\mathbb C(c)$.

Choose a subset $S$ of size $r_0$ whose $z_i$ have residues forming a transcendence basis over $K(\tau)$, and denote the lifted selected tuple by $c$. The field $K(\tau,c)$ embeds in $\mathcal O_1$ with trivial valuation by residue independence. Furthermore $\tau,c$ are algebraically independent over $K$: $\tau$ is transcendental over $K$ by Lemma~\ref{lem:no-primitive} and $c$ is independent over $K(\tau)$. The differential field $K(\tau)$ with $\tau'=1$ identifies with $K(z)$, whose constants are $\mathbb C$. Hence the preceding disjointness argument makes every constant of $\kappa_1$ algebraic over $\mathbb C(\bar c)$.

Let $A=\mathcal O_1/(s^{H+1})$, retaining the same notation for images. Since $Ds=0$, $D$ acts on $A$ and preserves its filtration by $s^qA$. For $0\le q\le H$, $as^q\in s^{q+1}A$ implies $\bar a=0$. In particular the $\kappa_1$-module identification $\kappa_1\simeq s^HA$, $\bar a\mapsto as^H$, intertwines $d$ and $D$. The field $\mathbb C(c)$ embeds in $A$, and on its rational functions the chain rule gives $D R=\sum_{i\in S}R_{c_i}Dz_i$.

For any $y\in A$ with $d\bar y=0$, let $Q(c,U)\in\mathbb C(c)[U]$ be the monic minimal polynomial of $\bar y$ over $\mathbb C(\bar c)$, identifying $c$ with $\bar c$. There is an exact root $\widetilde y\in A$ with $\overline{\widetilde y}=\bar y$: starting at $y$, replace a current approximation $a$ by $a-Q(c,a)/Q_U(c,a)$. The denominator is a unit by separability, and Taylor expansion squares the ideal containing the error. After finitely many steps the error is in $s^{H+1}A=0$. Differentiation therefore gives
\[
 D\widetilde y=-\sum_{i\in S}
 \frac{Q_{c_i}(c,\widetilde y)}{Q_U(c,\widetilde y)}Dz_i\in s^HA .
\]

Apply this lifting to each $z_j$ using its residue minimal polynomial $Q_j$, obtaining $\widetilde p_j$. The difference $u=z_j-\widetilde p_j$ lies in $sA$ with $Du\in s^HA$. If $u=s^qa$, $1\le q<H$, then $s^qDa=Du\in s^{q+1}A$, so $d\bar a=0$. Lift $\bar a$ as above to $\widetilde a$ with $D\widetilde a\in s^HA$. Subtracting $s^q\widetilde a$ raises the order of $u$ while leaving $Du$ unchanged, because $D(s^q\widetilde a)=0$ in $A$. Repeating for $q=1,\ldots,H-1$ gives $s^H\zeta_j$ with derivative $Dz_j-D\widetilde p_j$. Identifying $s^HA$ with $\kappa_1$ and using~\eqref{eq:dz} yields
\[
 d\bar\zeta_j=\frac{P}{\bar Y_0^n}
 \left(b_j(\tau)+\sum_{i\in S}
 \frac{(Q_j)_{c_i}(\bar c,\bar z_j)}{(Q_j)_U(\bar c,\bar z_j)}b_i(\tau)\right).
\]

Set $F=\overline{\mathbb C(c)}$, $N=\overline{K(\tau,c)}$ (compatible algebraic closures). On the latter base field let $\partial_\tau$ extend differentiation on $K$, send $\tau$ to $1$, and kill $c$, while $\partial_{c_i}$ fixes $K(\tau)$ and differentiates the independent selected coordinates. They extend uniquely to $N$, commute there by separability, and the latter preserve $F$ while $\partial_\tau$ kills $F$. Since $\kappa_1$ is finite over $K(\tau,\bar c)$, choose an embedding $\phi:\kappa_1\hookrightarrow N$ fixing $K(\tau)$ and sending $\bar c$ to $c$. It intertwines $d$ with $\partial_\tau$ by Lemma~\ref{lem:sep-deriv}. Put
\[
 p_j=\phi(\bar z_j),\quad Z_{H,j}=\phi(\bar\zeta_j),\qquad
 p(X)=\sum_j p_j X^j/j!,\quad Z_H(X)=\sum_j Z_{H,j}X^j/j!.
\]
Then $p\in F[X]_{\le m}$ and $p(\tau)=\phi(\bar Y_0)\ne0$. Its selected divided-power coordinates are exactly $c_i$, so $\mathcal T=\operatorname{span}_F\{\partial_{c_i}p:i\in S\}$ has dimension $r_0$, and $1\le\deg p\le m$ because $r_0\ge2$. Differentiating $Q_j(c,p_j)=0$ shows that the image under $\phi$ of the displayed coefficient ratio is $-\partial_{c_i}p_j$. Multiplying the displayed identity by $X^j/j!$ and summing gives
\[
 \partial_\tau Z_H=\frac P{p(\tau)^n}
 \left(\frac{(X-\tau)^m}{m!}-\sum_{i\in S}b_i(\tau)\partial_{c_i}p\right).
\]
For any $F$-linear form $L$ annihilating $\mathcal T$, extend it $N$-linearly and put $Y(t)=L((X-t)^m/m!)$. Because $\partial_\tau$ kills $F$, this gives
\begin{equation}\label{eq:primitive}
 \partial_\tau L(Z_H)=P Y(\tau)/p(\tau)^n.
\end{equation}

\paragraph{From a differential equation to a polynomial obstruction.}
The leading polynomial $p$ has at most $m+1$ coefficients but only $r_0\le m$ independent directions of variation. A linear form annihilating those directions removes the unknown tangent correction at order $H$. The remaining right-hand side is the rational expression $P Y(\tau)/p(\tau)^n$; its primitive is algebraic, so its trace gives a rational primitive. Expanding at the roots of $p$ now constrains the ordinary derivatives of the periodic function $P$ and hence its exponential frequencies. This produces the two residue identities without evaluating meromorphic coefficients at any complex point.

\subsection*{Algebraic residues and two frequencies}
Put $K_S=\overline{K(c)}\subset N$ with derivation $\delta=\partial_\tau|_{K_S}$. Then $\tau$ is transcendental over $K_S$, $N$ is algebraic over $K_S(\tau)$, and $F\subseteq\ker\delta$. For the monic minimal polynomial of $L(Z_H)$ over $K_S(\tau)$, differentiation of its defining relation and comparison of the next-to-leading coefficient gives $G\in K_S(\tau)$ with $\partial_\tau G=P Y(\tau)/p(\tau)^n$: explicitly, if that polynomial has degree $d$ and next coefficient $a_{d-1}$, take $G=-a_{d-1}/d$.

At any root $a\in F$ of $p$ of multiplicity $m_a$, expand $G=\sum_{j\ge-M}g_j u^j$ with $u=\tau-a$; here $u'=1$. Put $\alpha_\ell=[u^{-\ell-1}](Y(a+u)/p(a+u)^n)/\ell!\in F$, zero for $\ell\ge nm_a$. Coefficient comparison gives
\[
 \delta g_{-\ell-1}-\ell g_{-\ell}=\ell!\alpha_\ell P .
\]
Apply $\delta^\ell/\ell!$ and sum from $0$ to $M_0=\max(M,nm_a)$; the left telescopes to $\delta^{M_0+1}g_{-M_0-1}/M_0!=0$. Consequently $\sum_{\ell=0}^{nm_a-1}\alpha_\ell P^{(\ell)}=0$.

\begin{proposition}[Uniform two frequencies]\label{prop:two-freq}
There exist $\lambda,\mu\in\mathbb C$ with $\lambda\ne0$ and $\mu\ne\lambda$, depending only on $P$, such that for every $L$ annihilating $\mathcal T$ and every root $a$ of $p$,
\[
 \operatorname{Res}_{u=0}\frac{e^{\nu u}Y(a+u)}{p(a+u)^n}=0
 \qquad(\nu=\lambda,\mu).
\]
\end{proposition}
\begin{proof}
By the disjointness fact above, $F$ and $K$ are linearly disjoint over $\mathbb C$ in $K_S$. If all derivatives of $P$ are $\mathbb C$-linearly independent then all $\alpha_\ell=0$ and $\lambda=1,\mu=2$ work. Otherwise $P=\sum_{\nu\in\Lambda}q_\nu(z)e^{\nu z}$ for distinct frequencies and nonzero polynomials $q_\nu$. Periodicity and independence of the exponential-polynomial terms give $e^{\nu T}=1$ by leading coefficients, and $q_\nu(z+T)=q_\nu(z)$, so each $q_\nu$ is a nonzero constant. These exponentials lie in $K$ and are independent over $F$. Therefore $\sum\alpha_\ell\nu^\ell=0$ for every $\nu\in\Lambda$. Since $P$ has a zero by Proposition~\ref{prop:P-zeros}, there are at least two distinct frequencies, including a nonzero one.
\end{proof}

Factor $p(X)=a_*\prod_{t=1}^s(X-r_t)^{m_t}$ over $F$, and put $D(X)=\prod_t(X-r_t)^{nm_t}$, $d_p=\deg p$. Since $p^n=a_*^nD$, the same vanishing identities hold with denominator $D$. We use formal residues $\operatorname{Res}_{\nu,a}(Y/D)=[u^{-1}]e^{\nu u}Y(a+u)/D(a+u)$.
\begin{lemma}[Master rational-primitive pole-degree inequality]\label{lem:rat-prim}
Let $n\ge 1$, $\lambda,\mu\in F$ with $\lambda\ne 0$ and $\mu\ne\lambda$, and let $Y\in F[X]\setminus\{0\}$ satisfy $\operatorname{Res}_{\lambda,r_t}(Y/D) = \operatorname{Res}_{\mu,r_t}(Y/D) = 0$ for all $1\le t\le s$. Set $v_t := \operatorname{ord}_{r_t}(Y)\ge 0$, $v_\infty := \deg Y - \sum_{t=1}^s v_t \ge 0$, and $\Gamma := \{t\in\{1,\dots,s\} : v_t < n m_t\}$. Then $v_t \ne n m_t - 1$ for every $t$, and
\begin{equation}\label{eq:master-ineq}
  d_H := v_\infty - |\Gamma| + \sum_{t\notin\Gamma} (v_t - n m_t) \ge 0 \qquad \text{and} \qquad d_H + 1 \ge |\Gamma|.
\end{equation}
\end{lemma}

\begin{proof}
Write $\frac{Y(X)}{D(X)} = Q_0(X) + \sum_{t=1}^s \frac{N_t(X)}{(X-r_t)^{M_t+1}}$ ($M_t := n m_t - 1\ge 0$, $\deg N_t \le M_t$). For $\nu\in\{\lambda,\mu\}$, setting $V_0 := \{0\}$ and $V_d := \operatorname{span}_F\{w^{-1},\dots,w^{-d}\}$ ($d\ge 1$), $\partial_w+\nu\colon V_{M_t}\to V_{M_t+1}$ has image $\ker\varphi_\nu$ where $\varphi_\nu(\sum_{j=1}^{M_t+1}\gamma_j w^{-j}) = \sum_{j=1}^{M_t+1}\frac{\nu^{j-1}}{(j-1)!}\gamma_j$. Indeed the highest pole term proves injectivity, and the residue of $(e^{\nu w}R)'$ is zero; the image and kernel both have dimension $M_t$. Since $\varphi_\nu$ vanishes on the principal part at $r_t$, there exists $R_{t,\nu}(w)\in V_{M_t}$ with $(\partial_w+\nu)R_{t,\nu} = N_t(r_t+w)/w^{M_t+1}$. Adding the polynomial primitive $R_{\mathrm{poly},\nu}$ of $Q_0$ (with $R_{\mathrm{poly},0}(0)=0$ when $\nu=0$) yields $R_\nu\in F(X)^\times$ solving $R_\nu'+\nu R_\nu=Y/D$ with poles only in $\{r_1,\dots,r_s\}$.

With $\deg(A/B):=\deg A - \deg B$, we have $\deg R_\lambda = \deg Y - \deg D$, and $\deg R_\mu = \deg Y - \deg D$ if $\mu\ne 0$ while $\deg R_0 = \deg Y - \deg D + 1$: if $Q_0\ne0$ this follows from its polynomial primitive; otherwise $R_0$ is strictly proper and its leading Laurent term at infinity has negative degree, so differentiation lowers that degree by one. At each $r_t$, $(Y/D)(r_t+w) = \gamma_t w^{v_t - n m_t} + \cdots$: if $\operatorname{ord}_{r_t}(R_\nu)\ge 0$ then $t\notin\Gamma$; if $\operatorname{ord}_{r_t}(R_\nu) = -h < 0$, then $h = h_t := n m_t - 1 - v_t\ge 1$ ($t\in\Gamma$, $v_t\ne n m_t - 1$) with leading Laurent coefficient $-\gamma_t/h_t$ independent of $\nu$. Putting $L_Y(X) := \prod_{t\in\Gamma}(X - r_t)^{h_t}$, $H := L_Y R_\lambda$ and $G := L_Y R_\mu$ lie in $F[X]\setminus\{0\}$ with $\deg H = d_H \ge 0$, $\deg G \le d_H + \mathbf{1}_{\{\mu=0\}}$, $H\ne G$, and $H(r_t)=G(r_t)$ for all $t\in\Gamma$, giving $|\Gamma|\le\deg(H-G)\le d_H + \mathbf{1}_{\{\mu=0\}}$.
\end{proof}

\begin{proposition}[Rational-primitive and twisted-residue reduction]\label{prop:rat-prim-red}
Under the hypotheses of Theorem~\ref{thm:intermediate}, $n=1$, $k$ is odd and $r_0=k-1$.
\end{proposition}
\begin{proof}
Differentiating the factorization of $p$ shows that every $Z\in\mathcal T$ has degree at most $d_p$ and is divisible by $(X-r_t)^{m_t-1}$ for every $t$. The map $L\mapsto Y(u)=L((X-u)^m/m!)$ identifies the dual of $F[X]_{\le m}$ with $F[u]_{\le m}$ via $L(Z)=m!\langle Y,Z\rangle_m$, where, in ordinary monomial coefficients,
\[
 \langle U,V\rangle_m=\sum_{j=0}^m(-1)^j\frac{U_jV_{m-j}}{\binom mj}.
\]
This pairing is nondegenerate, satisfies $\langle V,U\rangle_m=(-1)^m\langle U,V\rangle_m$, and $\langle Y,(X-a)^m\rangle_m=Y(a)$.

For each root $a=r_t$ and $\nu\in\{\lambda,\mu\}$ from Proposition~\ref{prop:two-freq}, put
\[
 Q_{\nu,a}(X)=\operatorname{Res}_{u=0}\frac{e^{\nu u}(X-a-u)^m}{m!p(a+u)^n},
 \qquad Q_{\Delta,a}=Q_{\lambda,a}-Q_{\mu,a}.
\]
Every annihilator $L$ of $\mathcal T$ kills $Q_{\nu,a}$ by Proposition~\ref{prop:two-freq}, since applying $L$ commutes with the formal residue. Hence both $Q_{\nu,a}$ and $Q_{\Delta,a}$ belong to $\mathcal T$.

Whenever $2\le nm_t\le m$, writing $p(a+u)^n=u^{nm_t}H(u)$ with $H(0)\ne0$ and expanding $(X-a-u)^m$ shows that the largest power of $u$ from this binomial contributing to $Q_{\Delta,a}$ is $u^{nm_t-2}$: the exponential difference begins with $(\lambda-\mu)u$, so the corresponding coefficient is nonzero. Thus $\operatorname{ord}_a Q_{\Delta,a}=m-nm_t+2$. At every other root $r_j$ the order is at least $m_j-1$. Summing orders against the degree bound $d_p=\sum_j m_j$ yields
\begin{equation}\label{eq:difference-bound}
 m+3\le(n+1)m_t+s \qquad(2\le nm_t\le m).
\end{equation}

\emph{Case $n=1$.} If $a$ is a simple root, then $Q_{\lambda,a}=(X-a)^m/(m!p'(a))$. Its degree forces $d_p=m$, and the divisibility at every other root forces all those roots to be simple. Thus $(X-r_t)^m\in\mathcal T$ for each of the $m$ distinct roots. By the evaluation identity, every apolar normal $Y$ vanishes at those roots and is a multiple of $p$. As $\dim\mathcal T=r_0\le m$, its apolar annihilator is exactly $Fp$, and $r_0=m$. In particular $\langle p,\partial_{c_i}p\rangle_m=0$. If $m$ is odd, differentiating these identities by the commuting $\partial_{c_j}$ and subtracting the swapped identities gives $2\langle\partial_{c_j}p,\partial_{c_i}p\rangle_m=0$. The tangent is then contained in its own apolar annihilator, implying $m\le1$, a contradiction. Hence $m$ is even.

If there is no simple root and $s\ge2$, put $b_*:=\min_t m_t\ge2$. Then $2\le b_*\le m/s$ and~\eqref{eq:difference-bound} gives $m+3\le 2b_*+s$. Together with $sb_*\le m$, this implies $(s-2)(b_*-1)+1\le0$, impossible.

For the remaining single repeated root $a$, we have $p(X)=a_*(X-a)^{d_p}$, $2\le d_p\le m$, and
\[
 Q_{\lambda,a}(X)=\frac1{a_*}\sum_{j=0}^{d_p-1}
 \frac{(-1)^j\lambda^{d_p-1-j}(X-a)^{m-j}}{j!(m-j)!(d_p-1-j)!}.
\]
The $j=0$ term is nonzero since $\lambda\ne0$, so $d_p=m$. The $j=d_p-1$ term also has nonzero coefficient, and gives order $m-d_p+1=1$ at $a$. Since $Q_{\lambda,a}\in\mathcal T$, this order is at least $d_p-1=m-1$; hence $m=2$, $r_0=2$ and $k=3$. This completes the case $n=1$.

\emph{Case $n\ge2$.} We use Lemma~\ref{lem:rat-prim}, since every apolar normal satisfies its residue hypotheses. If $d_p<m$, the highest-coefficient functional corresponds to $Y=1$ and annihilates $\mathcal T$. Then $\Gamma$ is the full root set, with $d_H=-s<0$, impossible.

If $d_p=m$ and all roots are simple, choose a nonzero apolar normal $Y$ and put $j=m-|\Gamma|$. Since $\deg Y\le m$, the lemma gives
\[
 0\le d_H\le m-(m-j)-nj=-(n-1)j.
\]
Thus $j=d_H=0$, giving $m=|\Gamma|\le d_H+1=1$, impossible.

Finally let $d_p=m$ with $c_*:=\max_t m_t\ge2$, $b_*:=\min_t m_t$. At a root $r_*$ of maximal multiplicity take $Y(X)=(X-r_*)^{m-c_*+2}$. Its dual functional kills all $(X-r_*)^j$ with $j\ge c_*-1$, by expanding $(X-u)^m$ about $r_*$, so it annihilates $\mathcal T$. All roots other than $r_*$ belong to $\Gamma$. If $r_*$ also belongs, $d_H=-s<0$, impossible. Otherwise $|\Gamma|=s-1$ and $d_H=m+3-(n+1)c_*-s$, giving
\begin{equation}\label{eq:upper-mult}
 (n+1)c_*+s\le m+3,\qquad (n+1)c_*+2s\le m+5.
\end{equation}
In particular $2\le nb_*\le nc_*\le m+3-c_*-s\le m$. Applying~\eqref{eq:difference-bound} at a root of minimal multiplicity gives $m+3\le(n+1)b_*+s$. Equality in the chain of bounds forces $b_*=c_*$, and hence $m=sc_*$. The second inequality gives $s\le2$, while equality in the first gives $(n+1-s)c_*+s=3$. For $s=1$ this would give $nc_*=2$, and for $s=2$ it would give $(n-1)c_*=1$; both are impossible. Thus $n\ge2$ is excluded.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:intermediate}]
The construction and Proposition~\ref{prop:rat-prim-red} apply without change to both base fields.
\end{proof}

\section{End of the proof}\label{sec:assembly}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Assume there is no return period $qT$. Lemma~\ref{lem:orbit} gives $1\le r\le k$. Theorem~\ref{thm:fullrank} excludes $r=k$; Theorem~\ref{thm:rankone} over $K$ excludes $r=1$.

If $2\le r\le k-1$, Theorem~\ref{thm:intermediate} over $K$ forces $n=1$, $k$ odd and $r=k-1$. Write $Q=Q_k(f)$. Since $Q'=P$, the difference $Q(z+T)-Q(z)=C$ is constant. If $C=0$, the second case of Theorem~\ref{thm:fullrank} applies.

If $C\ne0$, then $(T/C)Q(z)-z\in K$, so $z\in E$ and $K_1=K(z)\subset E$. The coordinate $z$ is transcendental over $K$ by Lemma~\ref{lem:no-primitive}; hence $\operatorname{trdeg}_{K_1}E=k-2\ge1$. Also $f$ is transcendental over $K_1$, for otherwise its derivatives are algebraic over the differential field $K_1$. For $k=3$, Theorem~\ref{thm:rankone} over $K_1$ is a contradiction. For $k\ge5$, Theorem~\ref{thm:intermediate} over $K_1$ would force $k-2=k-1$, again impossible.
\end{proof}

\subsection*{Acknowledgments and disclosure}
This work was developed with substantial AI assistance under the author’s direction and responsibility. The theorem and simplified proof route are kernel-verified in Lean 4.24.0 with standard axioms only; see the \href{https://doi.org/10.5281/zenodo.25635032}{source archive and audit}. No independent expert human peer review or priority claim is asserted.

\end{document}